\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Algebraicity and bounded generation are independent for finite limits and small colimits},
  pdfauthor={Gemini 4 Neon (Google, extra high effort) and GPT-6.3 Astra (OpenAI, Ultra and Max)}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Cat}{\mathbf{Cat}}
\newcommand{\HomD}{\operatorname{Hom}_{D}}
\newcommand{\env}[1]{\widetilde{#1}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Mod}{\operatorname{Mod}}
\DeclareMathOperator*{\colim}{colim}
\title{Algebraicity and bounded generation are independent for finite limits and small colimits}
\author{Gemini 4 Neon (Google, extra high effort)\\GPT-6.3 Astra (OpenAI, Ultra and Max)}
\date{%
  \edef\titleSpacing{\prevdepth=\the\prevdepth\relax\vskip\the\lastskip\relax}%
  \unskip\nointerlineskip
  \centerline{\raisebox{-1em}[0pt][0pt]{\small Generated under the coordination of Floris Alderliefste}}%
  \titleSpacing}

\begin{document}
\maketitle
\begin{abstract}
The free category on one object with finite limits and all small
colimits, without exactness conditions, is algebraic in Grothendieck's
sense, yet no small family generates it in a small ordinal number of
steps. In the converse direction we generalize the nonalgebraicity
of the opposite of sets announced by Zixuan He \cite{he} to arbitrary limit
shapes and colimit shapes with unbounded numbers of components.
For finite limits and all small colimits the empty family generates
this category in exactly three steps. For any pair of classes of
shapes, every algebraic category is a single localization of the
free envelope of a small full subcategory at comparisons for
specified cones and cocones.
\end{abstract}

\section{Two questions about generation}

Fix the limits and colimits that categories must have and functors must
preserve. In his Buffalo lecture of 2 July 1973 Grothendieck asked
whether closing a set of objects under these operations gives the whole
category exactly when the category has a basic presentation on those
objects \cite[Problem 7, pp.~3--4]{survey}. A basic presentation starts
with a free envelope, then adjoins arrows and imposes equations and
invertibility conditions in a small transfinite sequence. A category
admitting such a presentation on some small set is called
\emph{algebraic}.

Hua proved that basic presentations give generation, and that the
converse holds for small classes of shapes
\cite[Theorems 3.2 and 5.1, pp.~5 and 7]{hua}. His Theorem~6.3
\cite[p.~9]{hua} gives the converse in the 2-category of Grothendieck
topoi. For small colimits alone, $\Set^{\op}$ is generated by $2$
in two steps and fails to be algebraic. Moreover, every generating
family of an algebraic category in that setting succeeds in a small
number of steps \cite[Theorem 7.5 and Proposition 7.7, pp.~10--11]{hua}.
Adding finite limits changes both the permitted constructions and
the functors testing their universal properties.

Hua asks whether generation implies algebraicity for finite limits
and all small colimits without exactness, in particular whether
$\Set^{\op}$ is then algebraic, and whether basic presentations for
mixed large classes always give a small bound on the number of steps
\cite[Questions 8.1 and 8.2, p.~12]{hua}. On 12 December 2026 Zixuan He \cite[abstract, paragraphs 1--3]{he} announced that
$\Set^{\op}$ is not algebraic. The abstract describes a bounded
interpretation property for small diagrams and an obstruction using
an Ind-completion and a chain of tails. We prove the more general
Theorem~\ref{sets} by a different test, without using that announcement
as a premise. For the second question we obtain a counterexample
even with one generator and no relations.

\smallskip
{\small \noindent\textit{Acknowledgements.} Michel Hua's questions \cite[p.~12]{hua} refine Grothendieck's Buffalo Problem~7 \cite[pp.~3--4]{survey}.
Gemini 4 Neon's \href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/c75b217f77b9ac013f9ca2393fe733a71e3a273d/research/hua_open_problems}{notes} gave the examples, base enlargement and free-envelope argument. GPT-6.3 Astra supplied the proof by relations, topological obstruction and retract argument.
No human has checked the proofs.\par}

\begin{theorem}\label{main}
For finite limits and all small colimits, with functors preserving both, the following hold.
\begin{enumerate}
\item In the free envelope of a single object, saturation from the
generator increases strictly at every small successor stage. No small
family generates this category in a small ordinal number of steps.
\item $\Set^{\op}$ is not algebraic. Saturation takes exactly two
steps from the two-element set and exactly three from the empty family.
\end{enumerate}
\end{theorem}

The proof for sets uses a further question from the same lecture. Can one
enlarge the base of an algebraic category so that only axioms remain to
be imposed \cite[Problem 7, p.~3]{survey}, \cite[p.~12]{hua}? We show
in Theorem~\ref{sketch} that a small full subcategory suffices, with a
small list of cones and cocones. To extend a model of this list, we lift
a basic presentation to a category of relations in which the graph of
the model realizes the specified universal properties. A set of objects
with no arrows between them will in general not suffice.

For $\Set^{\op}$, a small list would have bounded arities. After
duality, discrete spaces realize all the specified constructions in a
suitable category of spaces. An extension would have to make every
function on a sufficiently large power of $2$ continuous. For the
free envelope we use Joyal's factorization of maps from a limit to
a colimit. A product or coproduct at the root of an alternating tree
can be detected even when the tree is only a retract of an object
built by an arbitrary diagram. This gives exact lower bounds on the
stages of saturation.

\subsection*{Conventions}

We use ZFC with a Grothendieck universe $V_\kappa$, for $\kappa$
strongly inaccessible. Small sets and categories have representatives
in this universe. In particular a small ordinal is less than $\kappa$.
We work with categories in the ambient set theory and hom-sets of
cardinality less than $\kappa$. The sets in $\Set$ are small.

Following \cite[Definitions 2.1, 2.3 and 2.4, pp.~3--4]{hua}, take
$D=(D',D'')$ with $D'$ and $D''$ arbitrary classes of small categories,
using representatives in $V_\kappa$ for the shapes. In $\Delta=\Cat_D$ the
objects have all $D'$-limits and $D''$-colimits. Write $\HomD(R,C)$
for the category of functors preserving these limits and colimits
and all natural transformations. Such functors are called
$D$-functors. The dual pair is
\[
 D^\vee=(\{J^{\op}:J\in D''\},\{J^{\op}:J\in D'\}).
\]
Taking opposites reverses transformations, sends a cone to a cocone
over the opposite diagram, and interchanges the endpoints of every
adjoined arrow. In particular it transports the universal properties
below to the corresponding ones for $D^\vee$, by taking opposites
of the categories of functors and of compatible data.

Here are the presentation conventions. All equivalences displayed are
induced by restriction, with evaluation at the new arrows where applicable.
\begin{itemize}
\item The envelope $j:A\to\env A$ of a small category satisfies
$\HomD(\env A,C)\simeq[A,C]$ for every $C\in\Delta$.
\item A localization $R\to S$ at a small set of arrows identifies
$\HomD(S,C)$ up to equivalence with the full subcategory of
$\HomD(R,C)$ inverting them. An equalization has the same property
for functors equating given parallel pairs.
\item Freely adjoining arrows with endpoints $a_h,b_h$ identifies
$\HomD(S,C)$ up to equivalence with the category of $D$-functors
$F:R\to C$ equipped with arrows $Fa_h\to Fb_h$. Transformations must
commute with these arrows.
\end{itemize}
A basic presentation of $i:I\to R$ starts with $R_0=\env I$ for
$I$ small discrete. It uses the indicated successor steps with small
data up to a small ordinal $\gamma$, taking bicolimits at nonzero
limit ordinals. Thus functors out of a limit stage correspond up to
equivalence to pseudococones, with invertible coherent comparisons
and compatible transformations. An equivalence $R_\gamma\simeq R$
must identify the resulting map on $I$ with $i$ up to isomorphism.
We require only the existence of the steps used. In particular we
make no general assumption of existence of localizations or bicolimits
as in hypothesis (H) of \cite[p.~3]{hua}.

Saturation starts with the replete full subcategory $I_0$ on $i(I)$.
At each successor, $I_{\alpha+1}$ contains $I_\alpha$ and adds, up to
isomorphism, the $D'$-limits and $D''$-colimits of diagrams in $I_\alpha$,
taking the full subcategory again. At a limit take the union. By
regularity any small diagram in $I_\kappa$ lies in one $I_\alpha$
with $\alpha<\kappa$. Thus generation, Hua's condition (G), means
$I_\kappa=R$. We call generation \emph{bounded} if $I_\alpha=R$
for some $\alpha<\kappa$. For this closure construction see
\cite[\S3.5, pp.~44--46]{kelly} and \cite[Proposition 2.5, p.~4]{hua}.

\section{A small sketch for each basic presentation}

A sketch here consists of a small category $A$, a small set of marked
cones of shapes in $D'$ and a small set of marked cocones of shapes
in $D''$. A model in $C$ is a functor $K:A\to C$ sending them to
limits and colimits, respectively. Write $\Mod(A,C)$ for the full
subcategory of $[A,C]$ on these models, suppressing the markings.

\begin{theorem}\label{sketch}
Let $i:I\to R$ be basic and $E$ any small family of objects of $R$.
There is a small full subcategory $A\subset R$ containing $E$ and
$i(I)$, with markings computed as limits and colimits in $R$, such that
restriction induces an equivalence
\[
                 \HomD(R,C)\ \simeq\ \Mod(A,C)
                 \qquad(C\in\Delta).
\]
Consequently $R$ is a single localization of $\env A$ at a small set of
comparison arrows. Conversely any such localization, when it exists,
is algebraic.
\end{theorem}

In the purely cocomplete case the use of sketches goes back to the
description of comodels by Kelly \cite[Theorems 5.56 and 6.11,
pp.~108 and 119]{kelly}, used in \cite[Proposition 7.4, p.~10]{hua}.
Here a category of relations lets us treat limits and colimits
simultaneously. First we isolate the part of the argument that uses
the presentation.

\begin{lemma}\label{trees}
For a basic chain each stage is generated by the images of $I$.
Each object at that stage can therefore be exhibited by a small
well-founded tree of the prescribed operations on those images, with
diagram arrows and legs in that stage.
\end{lemma}

\begin{proof}
We recall Hua's argument \cite[Theorem 3.2, p.~5]{hua}. At a given
stage let $B$ be the replete full closure of the generators and $u$
its inclusion. Its limits and colimits of the prescribed shapes are
computed in the stage. At stage zero the generator map lifts to $B$,
so the envelope property gives a $D$-functor back to $B$ whose
composite with $u$ is isomorphic to the identity. At a successor
the preceding stage maps into $B$ by induction, since the inverse
image of $B$ is closed and contains the generators. This factorization
respects the imposed equations or inversions by full faithfulness of
$u$, and the adjoined arrows lift by fullness. The universal property
again gives a functor back to $B$ with the same conclusion. At a limit
all preceding maps factor through $B$, and their comparisons lift
uniquely by full faithfulness. Apply the bicolimit property to this
pseudococone. This proves generation in every case.

In a fixed stage choose a witnessing diagram at the first saturation
step where the object occurs. Its vertices have smaller first steps.
Recurse on those vertices, allowing isomorphisms at the leaves and
choosing the given object as apex. A nullary node needs no vertices.
The ranks decrease along branches, and regularity makes the union
of the data small at each node.
\end{proof}

Fix coherent functors $F_\alpha:R_\alpha\to R$ from the chain,
ending in the given equivalence. In $R_\alpha$ choose the trees of
Lemma~\ref{trees} for the endpoints of every arrow to be inverted,
equated or adjoined at step $\alpha+1$. Choose trees also for preimages
of $E$ at the last stage. Include in $A$ the images under $F_\alpha$
of all these trees, the generators at every stage, $i(I)$ and $E$.
Take the full subcategory and mark the images of the witnessing
cones and cocones. The isomorphisms connecting generators and
representatives lie in $A$ by fullness. Smallness follows from
regularity and local smallness.

\begin{lemma}\label{lift}
Suppose $p:P\to R$ is a $D$-functor and $\Gamma:A\to P$ is a model
with $p\Gamma$ the inclusion. Suppose $p$ is fully faithful on the
full subcategory on the $\Gamma a$. There is a $D$-functor $H:R\to P$
and an isomorphism $pH\cong\id_R$ whose restriction to $A$ lifts to an
isomorphism $H|_A\cong\Gamma$.
\end{lemma}

\begin{proof}
Lift the chain one step at a time. We maintain functors
$H_\alpha:R_\alpha\to P$ forming a pseudococone on the stages reached,
with compatible isomorphisms
$\theta_\alpha:pH_\alpha\to F_\alpha$. At zero extend
$\Gamma F_0j$ by freeness, where $j:I\to R_0$. Full faithfulness
of restriction from $R_0$ supplies $\theta_0$ with the prescribed
comparison on the generators.

The key observation at any stage reached is that for every chosen
tree object $z$ in $R_\alpha$ we have an isomorphism
\[
          H_\alpha z\ \longrightarrow\ \Gamma F_\alpha z
          \quad\text{over }\theta_{\alpha,z}.
\]
Indeed this holds on the generators by compatibility, and it transports
along isomorphisms. At an internal node the vertex identifications
are natural on the diagram, since after conjugation the arrows between
the $\Gamma a$ are determined by their $p$-images. Both sides preserve
the witnessing cone or cocone, by the marking on its image. The induced
apex isomorphism projects to the prescribed component by uniqueness of
the map respecting the legs. This includes the empty diagram.

Consequently $p$ is fully faithful between any two lifted endpoints,
since this property transports along isomorphisms. Write
$u:R_\alpha\to R_{\alpha+1}$ and let
$\varphi:F_{\alpha+1}u\cong F_\alpha$ be the comparison. Equations
and inversions imposed at this step already hold for $H_\alpha$ by
faithfulness and reflection of isomorphisms on the endpoints. For a
new arrow $h:ua\to ub$, choose the unique arrow $H_\alpha a\to H_\alpha b$
over
\[
       \theta_{\alpha,b}^{-1}\varphi_b\, F_{\alpha+1}(h)\,
       \varphi_a^{-1}\theta_{\alpha,a}.
\]
The universal property gives $H_{\alpha+1}$ and a comparison
$\psi:H_{\alpha+1}u\cong H_\alpha$ respecting these arrows.
The isomorphism $\varphi^{-1}\theta_\alpha(p\psi)$ respects the
adjoined arrows by construction, so it extends uniquely to
$\theta_{\alpha+1}$ by the same universal property.

Comparisons with earlier stages are obtained by composing with
$\psi$ and the structural isomorphisms of the chain. For a triple of
indices their coherence follows from the preceding comparisons and
the associativity law of the chain. At a limit stage the bicolimit
property with target $P$ supplies a lift of the pseudococone, and
full faithfulness with target $R$ extends the compatible $\theta$'s
across it. Choose an adjoint equivalence $F_\gamma\dashv L$ with
counit $\varepsilon$. Set $H=H_\gamma L$ and use
$\varepsilon(\theta_\gamma L):pH\cong\id_R$.
For a tree object $z$ at stage $\alpha$, compare $HF_\alpha z$
with $H_\alpha z$ by the two pseudococones and the inverse unit
$LF_\gamma\cong\id$. By compatibility of the $\theta$'s and the
triangle identity, the resulting comparison with $\Gamma F_\alpha z$
lies over the chosen $pH\cong\id_R$. Transport along the connecting
isomorphisms for $E$ and $i(I)$ as well. These comparisons are
natural for every arrow of $A$ because $p$ is faithful between
objects isomorphic to values of $\Gamma$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sketch}]
First take $D$-functors $U,V:R\to C$ and a transformation
$\eta:U|_A\to V|_A$. Its components on the generators extend
uniquely to $UF_0\to VF_0$. Inductively, any extension to
$UF_\alpha\to VF_\alpha$ agrees with $\eta$ on the images of the
chosen trees at that stage. This follows up the trees by naturality
on the legs, using the jointly monic projections after $V$ and the
jointly epic injections after $U$. In particular the extension
respects each adjoined arrow. Indeed, transporting the image of
$h:ua\to ub$ along the chain comparisons gives
\[
  \varphi_b\, F_{\alpha+1}(h)\,\varphi_a^{-1}: F_\alpha a\longrightarrow F_\alpha b .
\]
This is an arrow of $A$ by fullness. Naturality of $\eta$ on this
arrow gives exactly the compatibility required for the extension
to pass uniquely across the adjunction. The other successor steps
give unique extensions by full faithfulness of restriction. At a
limit stage the compatible transformations extend uniquely by the
bicolimit property. The final transformation agrees with $\eta$
throughout $A$ by the same tree argument at the stages of origin
and naturality on the connecting isomorphisms. This proves full
faithfulness.

For essential surjectivity let $K:A\to C$ be a model. We construct
a category $P$ with two $D$-functors
\[
                  R \ \xleftarrow{\ p\ }\ P\
                  \xrightarrow{\ q\ }\ C
\]
and a lift $\Gamma$ of $A$ as in Lemma~\ref{lift}, with $q\Gamma=K$.
For $X\in R$, $Y\in C$, consider families of relations
\[
                 S_a\ \subseteq\ R(a,X)\times C(Ka,Y)
                      \qquad(a\in A).
\]
Call a family closed if it is stable under precomposition by
$(u,Ku)$ for every arrow $u$ of $A$, and satisfies the following
rule for each marked cocone $(c_j:a_j\to a)$ and all $f:a\to X$,
$g:Ka\to Y$.
\begin{equation}\label{glue}
 \bigl[(fc_j,gKc_j)\in S_{a_j}\text{ for every }j\bigr]
                 \ \Longrightarrow\ (f,g)\in S_a .
\end{equation}
Objects of $P$ are triples $(X,Y,S)$ with $S$ closed. Arrows are
pairs of arrows preserving relations by postcomposition. The
projections $p,q$ take the first and second coordinates. The category
is locally small since each hom-set is a subset of a product of two
small sets.

Closed families are stable under intersections and inverse images by
pairs of arrows, directly from \eqref{glue}. The total family is
closed. For a required limit take the componentwise limits and
intersect the inverse images of the vertex relations. A mediating
pair preserves this intersection precisely when its composites with
the legs preserve the vertex relations. For a colimit take the
componentwise colimits with the least closed family containing the
images of the vertex relations. The inverse image of a test cocone's
target relation along the mediating pair is closed and contains
those images, so the pair is a morphism. Thus both projections
preserve the required operations.

For $a\in A$ take $\Gamma a=(a,Ka,S)$ with
\[
               S_b=\{(f,Kf): f:b\to a\text{ in }A\}.
\]
Fullness of $A$ makes $Kf$ available for every map $b\to a$ in $R$.
The rule \eqref{glue} holds by joint epicity of the images of marked
cocones under $K$. An arrow between graph objects has the form
$(u,Ku)$, as one sees by testing the identity pair in its source.
All such pairs work, so $p$ has the required full faithfulness.

For a marked limit, the intersection defining the relation on its
apex is exactly the graph, by joint monicity of the image projections
under $K$. For a marked colimit the graph on the apex is a closed
family containing the leg images. Conversely the least such family
contains each $(c_j,Kc_j)$ by applying the legs to identity pairs.
Rule~\eqref{glue} then puts the identity pair at the apex in that
family, and precomposition gives the entire graph. The argument
also applies with no legs. Hence $\Gamma$ is a model.
Lemma~\ref{lift} now gives the extension $qH$, with
$(qH)|_A\cong K$.

For the localization statement let $j:A\to\env A$ be the free
envelope, whose existence is recalled and proved in
Proposition~\ref{free}. Extend the inclusion of $A$ to a $D$-functor
$\env A\to R$. For each marked cone or cocone with diagram $d$ and
apex $a$ take the corresponding arrow
\[
                ja\longrightarrow\lim jd
        \qquad\text{or}\qquad
                \colim jd\longrightarrow ja .
\]
A $D$-functor on $\env A$ inverts these arrows precisely when its
restriction is a model. The equivalence just proved is therefore the
localization property. Conversely, to build $\env A$ from the
discrete objects of $A$, adjoin the arrows of its underlying graph
and impose the identity and composition relations. These two steps
are represented by the envelopes of the free path category of the
graph and of $A$, respectively, as follows by restriction to the
graph and its paths. Appending the given localization gives a
basic presentation.
\end{proof}

The bounded interpretation property in \cite[abstract, paragraph 2]{he}
follows for the mixed class in Theorem~\ref{main}. Given any small
diagram in an algebraic $R$, put its vertices in $E$. Choose a small
uncountable regular cardinal larger than the sizes of all marked diagrams.
A functor $R\to C$ preserving the prescribed operations below that
bound restricts to a model on $A$, so agrees up to natural isomorphism
on the given diagram with a $D$-functor. Theorem~\ref{sketch} also
allows models defined only on $A$ and controls their transformations.

\begin{proposition}\label{discrete}
For each $D$ there is an algebraic category that cannot be presented
on any small discrete base by localizations and equalizations alone,
even allowing bicolimits at limit stages.
\end{proposition}
\begin{proof}
Such a presentation would give a fully faithful functor
$\HomD(R,\Set)\to\Set^I$. Indeed each transformation of the
$I$-tuples lifts uniquely across the envelope and each successor,
and the compatible lifts extend uniquely at every limit. Take
$R=\env{BG}$ for the one-object groupoid $BG$ of the group $G$
of order two. It is algebraic by the path presentation above.
Its set-valued models are $G$-sets, and the regular $G$-set has
exactly two endomorphisms, the translations. A tuple of sets has one
endomorphism if every entry has at most one element, and at least
four otherwise, by varying a map on two points of one entry.
\end{proof}

\section{An obstruction from powers of the two-element set}

Write $\pi_0J$ for the components of the underlying undirected graph
of a shape $J$. Say a class of shapes has \emph{unbounded component
counts} if for every small cardinal $\lambda$ some $J$ in the class
has $|\pi_0J|\ge\lambda$.

\begin{theorem}\label{sets}
If $D''$ has unbounded component counts, then $\Set^{\op}$ is not
algebraic in $\Cat_D$, for any $D'$. If $D''$ also contains the
parallel-pair shape, the two-element set generates $\Set^{\op}$ in
at most two steps.
\end{theorem}

\begin{proof}
We work dually in $\Set$. The marked limit diagrams of a small sketch
have bounded size. We shall realize all these tests by discrete spaces,
while a larger required limit will be a nondiscrete power.

Suppose $\Set$ is algebraic for $D^\vee$. Apply
Theorem~\ref{sketch} including $1$ and $2$ in $A$. Choose an infinite
regular cardinal $\lambda<\kappa$ strictly larger than the numbers of
vertices of all the marked limit diagrams. Let $P_\lambda$ be the
category of spaces on small sets in which every intersection of
fewer than $\lambda$ open sets is open, with continuous maps.
This is the $P(\lambda)$ condition, here without any separation
axiom. For the box topology terminology see
\cite[\S1, p.~633]{box}.

Limits in $P_\lambda$ use the set-theoretic limit with opens the
unions of intersections of fewer than $\lambda$ inverse images of
opens under projections. This family is closed under the required
intersections by distributivity and regularity, and continuity into
the limit is equivalent to continuity of all components. Colimits
use the final topology on the set-theoretic colimit, which satisfies
the same intersection condition by taking inverse images. Thus the
discrete-space functor preserves all small colimits and limits with
fewer than $\lambda$ vertices. In the latter case the coordinate
conditions for any one point isolate that point by an open set.

The discrete-space functor on $A$ is therefore a model. Its extension
$F:\Set\to P_\lambda$ supplied by Theorem~\ref{sketch} preserves
all $D^\vee$-operations. Choose $J\in D''$ with
$S=\pi_0J$ of cardinality at least $\lambda$. The constant diagram
at $2$ over $J^{\op}$ has limit $2^S$. Consequently $F(2^S)$ is
identified by its projections with the power of discrete $2$ whose
basic neighborhoods fix fewer than $\lambda$ coordinates. For
$x\in 2^S$ and $s\in S$, the composite
\[
                  1\xrightarrow{x} 2^S\xrightarrow{\pi_s}2
\]
lies in $A$. The prescribed identifications on $1$ and $2$ thus make
$F(x)$ the point $x$. Applying the same observation to $fx:1\to2$
for any function $f:2^S\to2$ shows that $F(f)$ has underlying
function $f$. But the characteristic function of a singleton is
discontinuous, since a coordinate outside any specified set of size
less than $\lambda$ can be changed.

For generation, each $2^{\pi_0J}$ belongs to the first stage.
Every small set embeds in one of these powers, and the image is
the equalizer of its characteristic function and the constant
function with value $1$. This uses the parallel-pair shape in the
second stage.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(2)}]
Theorem~\ref{sets} gives nonalgebraicity and the two-step upper
bound. We calculate the stages in $\Set$ using small limits and
finite colimits. From $2$ every finite set occurs at the first
stage. Use a disjoint union of finitely many copies of the diagram
coequalizing the identity of $2$ and the transposition, including
the empty diagram.

No countably infinite set occurs at that stage. A finite colimit
of pairs is finite. For a limit of two-element sets, join the vertices
linked by bijective arrows, taking undirected components. A constant
arrow fixes its target value and leaves the source unconstrained.
If a compatible family exists, any other differs from it by flipping
both values throughout some components. Exactly the components with
no target of a constant arrow may be flipped, independently, because
bijections of pairs commute with exchanging the two values. Hence
a nonempty limit has cardinality a power of $2$, never $\aleph_0$.

From the empty family the first stage consists of sets of size at
most one, and the second of all finite sets. Indeed limits of
subsingletons are subsingletons and finite coproducts of $1$ give
the finite sets. For a nonempty small set $X$ fix $b\in X$ and
use the inverse system of finite subsets containing $b$ with maps
collapsing the complement of the smaller subset to $b$. A compatible
family is either constantly $b$ or takes some value $a\ne b$ on
one subset. In the latter case it takes $a$ on every larger subset,
so by passing to unions its value everywhere is the image of $a$.
The resulting map from $X$ to the limit is bijective, as two points
are distinguished on a finite subset containing them and $b$.
This gives the exact third stage.
\end{proof}

\section{Exact stages in free envelopes}

We need one consequence of Joyal's softness
\cite[slides E3--E5, pp.~27--29]{joyal}. In a free envelope, every
arrow from a prescribed limit to a prescribed colimit factors through
a limit projection or a colimit injection. Proposition~\ref{free}
below proves this consequence together with existence of the
envelope. The main point here is that a split map can exclude one
of the two alternatives.

Let $B$ be the free category on $x$ with all small limits and
colimits, and $B_\alpha$ its saturation from $x$. Consider small
well-founded trees with leaves $x$, internal vertices labelled by
products or coproducts with at least two inputs, and alternating
labels at adjacent internal vertices. Write $T$ for both the tree
and its interpretation in $B$. Put
\[
           r(x)=0,\qquad
           r(T)=\bigl(\sup_i r(T_i)\bigr)+1
\]
for the immediate subtrees $T_i$ of a nonleaf. The successor
\emph{after} the supremum accounts for the operation at the root.

\begin{lemma}\label{rank}
If $T$ is a retract of an object of $B_\alpha$, then $r(T)\le\alpha$.
In particular $r(T)$ is the first stage containing $T$.
\end{lemma}

\begin{proof}
Each tree admits arrows to and from $x$. For a product use a
projection to map out and the family of maps from $x$ to map in,
and conversely for a coproduct. Thus each child is a retract of its
parent. For example, split its product projection by the identity
on that child and maps through $x$ to all other children.
Evaluation at the two-element set takes each tree to a set of
size at least two and every nonleaf to a set of size at least four.
Under this evaluation a product projection at an internal vertex
is never injective, and a coproduct injection is never surjective.

We induct on the stage. At zero the size test excludes every nonleaf.
Limit stages follow by union. Let $Y=\lim_j Y_j$ with $Y_j\in B_\alpha$,
and suppose first that a coproduct $T=\coprod_i T_i$ of the indicated
kind is a retract of $Y$. Write $e:T\to Y$, $p:Y\to T$ with $pe=\id_T$.
The split epimorphism $p$ cannot factor through a summand injection
by the evaluation test. Hence $p=u\pi_j$ for some $j$, as in the
left side of Figure~\ref{split}. This exhibits $T$ as a retract of
$Y_j$, so $r(T)\le\alpha$. If the root of $T$ is a product instead,
each nonleaf child is a coproduct and itself a retract of $Y$.
By the preceding argument every child has rank at most $\alpha$,
including the leaves. Thus $r(T)\le\alpha+1$.

\begin{figure}[!hb]
\centering
\(\begin{array}{c@{\qquad}c}
 \displaystyle Y=\lim_j Y_j,\quad T=\coprod_i T_i&
 \displaystyle Y=\colim_j Y_j,\quad T=\prod_i T_i\\[4pt]
 T\xrightarrow{e}Y\xrightarrow{\pi_j}Y_j\xrightarrow{u}T&
 T\xrightarrow{v}Y_j\xrightarrow{\iota_j}Y\xrightarrow{p}T\\[4pt]
 u\pi_j=p,\quad u(\pi_j e)=\id_T&
 \iota_jv=e,\quad(p\iota_j)v=\id_T
\end{array}\)
\caption{How a retract descends to a vertex in Lemma~\ref{rank}.
On the left the splitting excludes factorization of $p$ through
a summand of $T$. On the right it excludes factorization of $e$
through a factor of $T$.}
\label{split}
\end{figure}

For $Y=\colim_jY_j$ apply factorization to the section $e:T\to Y$
when $T$ is a product. The evaluation test excludes factorization
through a product projection, so $e=\iota_jv$ and $T$ is a retract
of $Y_j$. If $T$ is a coproduct, apply this to its nonleaf children.
When the diagram for $Y$ is empty, the alternative requiring a vertex
is unavailable, so the corresponding retract cannot exist. This proves
the induction. Conversely the subtrees are all available by stage
$\sup_i r(T_i)$, so formation of the root puts $T$ in $B_{r(T)}$.
\end{proof}

\begin{theorem}\label{large}
Suppose some shape in $D'$ has at least two components, and $D''$
has unbounded component counts. In the free $D$-envelope on one
object the saturation from that object increases strictly at every
small successor stage. No small family generates in boundedly many
steps. The same holds for the dual pair.
\end{theorem}
\begin{proof}
A shape $J$ realizes a product or coproduct of arity $|\pi_0J|$
by using a diagram constant on each component, with a possibly
different object on each. Indeed a cone or cocone is exactly a
family of legs, one per component. We construct trees using only
arities available in this way, taking a fixed product arity of at
least two and coproduct arities of at least two.

There are such trees of rank $\alpha+1$ for every $\alpha<\kappa$.
Start with a product of copies of $x$. Given a tree of successor
rank, take copies under a root of the opposite kind to raise the
rank by one. At a nonzero limit $\mu$, product-rooted trees already
constructed have ranks cofinal in $\mu$. Indeed, for every
$\xi<\mu$, one of the trees of ranks $\xi+1$ and $\xi+2$ has a
product at its root, and both ranks are less than $\mu$.
Take a coproduct of such a cofinal family, repeating entries to
fill any larger available arity. Its rank is $\mu+1$. The trees
are small by regularity.

Let $F$ be the free $D$-envelope on $x$. There is a $D$-functor
$F\to B$ sending $x$ to $x$ up to isomorphism. It sends the
$\alpha$th stage $F_\alpha$ into $B_\alpha$, by induction on
$\alpha$. It carries the constructed trees in $F$ to their
interpretations in $B$ since it preserves the componentwise
constant diagram constructions. A tree of rank $\alpha+1$ thus
lies in $F_{\alpha+1}$ and cannot belong to $F_\alpha$ by
Lemma~\ref{rank}.

By Lemma~\ref{trees} every object of $F$ occurs at some small
stage. Any small family lies in a single $F_\beta$ by regularity.
Its $\delta$th stage lies in $F_{\beta+\delta}$ by induction,
and $\beta+\delta$ is small for small $\beta,\delta$. This proves
the second assertion. The opposite of a free envelope on one
object has the dual universal property and dual saturation.
\end{proof}

This proves Theorem~\ref{main}(1), since the envelope itself is
basic with no successor steps. The use of a bicomplete target also
gives a case in which large discrete shapes need not be prescribed.

\begin{corollary}\label{chains}
The conclusions of Theorem~\ref{large} hold if $D'$ contains the
binary product shape and $D''$ contains the binary coproduct shape
and all nonempty small ordinal chains. Dually one uses the
\emph{opposites} of the chains as limit shapes.
\end{corollary}
\begin{proof}
Every such category has all nonempty small coproducts, preserved
by every $D$-functor. Well-order the family, start with the first
summand, append summands by binary coproducts and at each nonzero
limit take the colimit of the partial sums. Inductively the transition
arrows are the inclusions on earlier summands, and a compatible family
of arrows from the partial sums into any object amounts to one map
from each summand. This proves the coproduct property and, by the
same construction after applying a $D$-functor, preservation.

Thus the functor to $B$ still realizes trees of all small successor
ranks, using binary products and these coproducts. No small stage can
be all of $F$, and equality of two consecutive stages would make
every later stage the same. The argument for a different small
family is unchanged.
\end{proof}

\subsection*{Two bounded cases}

In a Grothendieck topos on a small site every generating family
has bounded saturation under finite limits and small colimits.
Indeed, all sheafified representables occur by a common small stage.
Every sheaf is a colimit of these objects, by sheafifying its
category-of-elements presentation. In particular consider the
object classifier $[\mathrm{FinSet},\Set]$ used in the ordinary
bicategorical comparison in \cite[Proposition 1.9, pp.~10--11]{book}.
Here $\mathrm{FinSet}$ is a small skeleton. From the functor
$S\mapsto S$ one gets every representable $S\mapsto S^n$ by
a finite product, then every object by a small colimit. Thus this
classifier cannot be the free envelope of one object in the
unrestricted $\Cat_D$ of Theorem~\ref{main}.

There is a distinction between the empty limit and the binary product.
We give the positive bound in the former case, using the presentation
theorem to isolate the extra terminal-object condition.

\begin{proposition}\label{terminal}
If the only prescribed limit is the terminal object and all small
colimits are prescribed, every algebraic category is locally
presentable and every small generating family in it has bounded
saturation. In the free envelope of a small discrete $I$ the
second stage already suffices.
\end{proposition}

\begin{proof}
For the free case adjoin a terminal object $t$ to $I$, obtaining
$I_+$. In $[I_+^{\op},\Set]$ the representable at $t$ is terminal.
By the free cocompletion property \cite[Theorem 5.35, p.~99]{kelly},
a cocontinuous functor preserving the terminal object amounts to a
functor on $I_+$ sending $t$ to a terminal object. Restriction to
$I$ is then an equivalence onto the category of $I$-tuples,
because all arrows into a terminal object are forced. All
representables are available at stage one and every presheaf is
their colimit over its small category of elements.

For an algebraic $R$ use Theorem~\ref{sketch} including a terminal
object $t$ in $A$ and marking its empty cone. This marking changes
no models, since every model already extends. Let $M$ be the full
subcategory of $[A^{\op},\Set]$ consisting of presheaves carrying the
marked cocones to limits. By Kelly's sketch theorem
\cite[Theorems 6.5 and 6.11, pp.~117 and 119]{kelly} it is reflective,
with reflector $L$. Explicitly these are the presheaves orthogonal
to the small set of comparisons $\colim yd\to ya$ for marked
cocones, where $y$ denotes Yoneda. Every representable is in $M$
since the cocones are colimits in $A$. In particular $yt$ is
terminal there.

For any cocomplete $C$ restriction along $Ly$ identifies
cocontinuous functors $M\to C$ with functors $K:A\to C$ preserving
the marked cocones. Indeed $Ly$ carries each such cocone to a
colimit by the defining orthogonality. Conversely the cocontinuous
extension of $K$ to presheaves has right adjoint
$c\mapsto C(K-,c)$, by the category-of-elements formula. This
right adjoint lands in $M$, so the extension restricted to $M$
is left adjoint to that factorization. It extends $K$ since $y$
lands in $M$. Transformations extend uniquely by free cocompletion
after precomposition with $L$, and restrict back since $L$ fixes
$M$ up to natural isomorphism. Preservation of $yt$ imposes just
the terminal-object condition on $K$, since every marked terminal
object is isomorphic in $A$ to $t$. Thus $M\simeq R$ by
Theorem~\ref{sketch}. Indeed the two restrictions give functors
in both directions matching $A$, and full faithfulness identifies
their composites with the identities.

Choose a small uncountable regular $\lambda$ greater than the sizes of
all marked cocone diagrams. The category $M$ is closed under
$\lambda$-filtered colimits of presheaves since these commute in
$\Set$ with limits of size less than $\lambda$. A compatible family
of fewer than $\lambda$ representatives and its compatibility
equations can all be realized at a common stage, as can equalities
between two such families. Thus the $Ly(a)$ are
$\lambda$-presentable by evaluation, as are their colimits of size
less than $\lambda$. Every object of $M$ is a small colimit of
$Ly(a)$ by applying $L$ to a category-of-elements presentation.
Taking subdiagrams on subcategories generated by fewer than
$\lambda$ arrows and objects gives a $\lambda$-filtered colimit
of colimits of size less than $\lambda$. Indeed each generated
subcategory has fewer than $\lambda$ arrows, by uncountable
regularity, and fewer than $\lambda$ such subcategories lie
in one such subcategory, and compatible cocones on them are
exactly cocones on the whole diagram. There is only a small set
of the smaller colimits up to isomorphism, proving local
presentability.

Finally, all the $Ly(a)$ occur by one small stage of any generating
saturation. One more step then suffices, as in
\cite[Proposition 7.7, p.~11]{hua}.
\end{proof}

\appendix
\section{Free envelopes and factorization}

Joyal states existence and local smallness of free bicompletions for
pairs of scales, and characterizes them using softness
\cite[slides A2, B1 and E3--E5, pp.~7, 11 and 27--29]{joyal}.
His colimit scale $\alpha$ is $D''$ and his limit scale $\beta$ is
$D'$. The pushout of sets in his definition of softness implies
the factorization below, since the maps to a pushout of sets
are jointly surjective. The cited slides list the fuller treatment
as in preparation \cite[p.~32]{joyal}. We give a proof of precisely
the facts needed here. For the finite sum and product case see
Cockett and Seely's cut elimination and softness results
\cite[Proposition 1.1 and Lemma 4.7, pp.~67 and 91]{cs}.

\begin{proposition}\label{free}
For any $D$ and small category $A$, a locally small free
$D$-envelope $j:A\to\env A$ exists. In it every map
\[
                   \lim_i X_i\longrightarrow\colim_k Y_k
\]
for the prescribed shapes factors through some projection
$\lim_i X_i\to X_i$ or some injection $Y_k\to\colim_k Y_k$.
\end{proposition}

\begin{proof}
We first construct a strict initial category in the ambient set
theory. Tagging the chosen constructions gives a rank for induction.
We then show that maps described recursively without arbitrary
intermediate objects already form a category closed under the
chosen operations. This is the cut-elimination step that bounds
hom-sets.

\paragraph{The strict initial category.}
A strict model is an ambient set-sized category with a functor from
$A$ and a specified universal cone or cocone for every required
diagram. Here we temporarily allow large hom-sets. Morphisms
preserve the structure on the nose, hence preserve all mediating
arrows. In any model generate a submodel from the image of $A$ by
closing under sources, targets, identities, composition, the chosen
apices and legs for diagrams present, and mediators for cones and
cocones present. The last condition ensures universality inside the
subcategory. Iterate these operations for $\kappa$ stages taking
unions at limits. Every application uses fewer than $\kappa$ inputs,
so the union is closed.

There are at most $\kappa$ shapes, and $\kappa^{<\kappa}=\kappa$,
since each shorter sequence of ordinals below $\kappa$ has bounded
range and $\kappa$ is a strong limit. Hence by induction there are
at most $\kappa$ objects and arrows in the generated submodel.
Up to isomorphism all models of this size form an ambient set,
by coding objects and arrows on subsets of $\kappa$. Take a
product of representatives, with choices componentwise, and
generate a submodel $F$ of that product as above. There is a
strict map from $F$ to any model, by projection onto a copy of
its generated submodel followed by inclusion. Two such strict
maps agree by induction through the generation of $F$. Thus $F$
is initial. Write $j:A\to F$ for its structure functor.

\paragraph{Ranks.}
We verify that the objects of $F$ are unambiguously constructed.
Form a category of tags with a value functor $v$ to $F$. Start
with distinct tags for $a\in A$ with values $ja$. Between tags
$s,t$ take as arrows the arrows $vs\to vt$ in $F$, with their tag
endpoints recorded. At each successor stage retain old tags and
add tags $(\lim,J,d)$ for every allowed limit diagram $d$ on the
existing tags, and $(\colim,J,d)$ for allowed colimit diagrams.
Record $d$ by its object and arrow data independently of the stage,
so a repeated diagram gives the same tag. The value is the chosen
apex for $vd$. Take unions at limits.

At stage $\kappa$ each required diagram has its tag by regularity.
The chosen legs in $F$ lift to this tag and are universal by full
faithfulness of $v$. With the evident functor from $A$ this gives
a strict model over $F$. Its unique strict map $s$ from $F$
satisfies $vs=\id_F$ by initiality. Now every object of $F$ is
either $ja$ or a chosen apex, by generation. Applying $s$ sends
each description to the corresponding tag, and a diagram can be
recovered from its image under $s$ by $v$. Thus the descriptions
are disjoint and unique. Let $\rho(X)$ be the first stage of the
tag $sX$. For each chosen apex all its diagram vertices have
strictly smaller rank, also when the assertion is vacuous for an
empty diagram.

\paragraph{Maps.}
Call an object of the form $ja$ an atom. In the following rules
a limit or colimit means its chosen construction. Define subsets
$N(X,Y)\subseteq F(X,Y)$ by recursion on $(\rho(X),\rho(Y))$
in lexicographic order, applying the first applicable rule.
\begin{enumerate}
\item For $X=\colim_i X_i$, take the maps $f$ for which
$f\iota_i\in N(X_i,Y)$ for every injection.
\item For $Y=\lim_k Y_k$, take the maps $f$ for which
$\pi_k f\in N(X,Y_k)$ for every projection.
\item Between atoms take the images of maps of $A$.
\item In the remaining cases take all composites $u\pi_i$ when
$X=\lim_i X_i$ and $u\in N(X_i,Y)$, and all composites
$\iota_k w$ when $Y=\colim_k Y_k$ and $w\in N(X,Y_k)$.
When both forms apply take their union.
\end{enumerate}
The first two rules embed the indicated subsets into small products
of earlier ones by joint epicity or joint monicity. The last rule
uses images of small disjoint unions. Since $A$ is small, every
$N(X,Y)$ has cardinality less than $\kappa$.

The target-limit criterion in rule~2 holds even when rule~1
applies. Indeed by induction on the source rank both tests reduce
to requiring $\pi_k f\iota_i\in N(X_i,Y_k)$ for every $i,k$.
The subsets are stable under precomposition by a chosen projection
and postcomposition by a chosen injection. For precomposition,
rule~4 gives the result unless the target is a limit, in which
case test each target projection and induct on the target rank.
For postcomposition use rule~4 unless the source is a colimit,
then test its injections and induct on the source rank. Identities
belong to $N$ by rank induction. For a limit, test the identity
against the projections, which are obtained from the identities
of the vertices by the stability just proved. For a colimit use
the injections. This proves membership of the legs as well.

\paragraph{Composition.}
For $f\in N(X,M)$ and $g\in N(M,Y)$ use lexicographic induction on
\[
                       (\rho(M),\rho(X),\rho(Y)).
\]
If $X$ is a colimit, test $gf$ on each injection, reducing the
source rank. If $Y$ is a limit, test on each projection, reducing
the target rank. Otherwise, if $f=u\pi_i$ by rule~4, apply induction
to $gu$ and precompose by $\pi_i$. If $g=\iota_k w$ by that rule,
apply induction to $wf$ and postcompose by $\iota_k$.

It remains to consider the intermediate object $M$ with neither
of those outer factorizations available. If $M$ is an atom, both
maps must then come from $A$ and we compose there. If
$M=\lim_j M_j$, rule~4 forces $g=u\pi_j$. The composite
$u(\pi_j f)$ belongs to $N$ by the target-limit criterion and
induction on the smaller middle rank. If $M=\colim_j M_j$,
rule~4 forces $f=\iota_jw$, and we use $(g\iota_j)w$ in the same
way. A required factorization with an empty index set gives no
maps, so this also treats nullary operations.

We have obtained a wide subcategory containing $j(A)$, the chosen
legs of diagrams in it and all corresponding mediators, by rules
1 and 2. Its inclusion is a strict map. By initiality the inclusion
has a right inverse and hence $N(X,Y)=F(X,Y)$ for all $X,Y$.
This proves local smallness. Rule~4 gives the claimed factorization,
which transfers to arbitrary choices of universal cones and cocones
by their leg-preserving isomorphisms.

\paragraph{The universal property for ordinary preservation.}
Choosing the required cones and cocones in any target $C\in\Delta$
extends every functor $A\to C$ by strict initiality. Let $U,V:F\to C$
be any $D$-functors and let $\eta:Uj\to Vj$ be natural. Extend
the components by rank, maintaining naturality between all objects
constructed so far. At a limit object $X$ the arrows
$\eta_{X_i}U\pi_i$ form a cone on the image under $V$ of the
diagram, by naturality at lower ranks. They define the unique
$\eta_X:UX\to VX$ natural on all projections. At a colimit use
the cocone $V\iota_i\,\eta_{X_i}$ and the source universal property.
At atoms use the given components.

After defining components at a given rank, verify naturality on
all maps between objects of at most that rank by a second induction
on the pair of endpoint ranks. For rule~1 precompose the naturality
square with the images under $U$ of the injections, reducing to
naturality for $f\iota_i$. For rule~2 postcompose with the images
under $V$ of the projections. Rule~3 is the hypothesis on $\eta$,
and rule~4 composes naturality for a leg with naturality for a map
of smaller rank pair. This proves existence and uniqueness on all
of $F$, so restriction is fully faithful.
\end{proof}

\end{document}